\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\author{Tae Coshida\\[-1pt]{\small Independent Researcher}\\[-2pt]{\small\href{https://orcid.org/0009-0005-8592-8389}{ORCID 0009-0005-8592-8389}}}
\date{\small Second edition \(\cdot\) 28 December 2026 \(\cdot\) Preprint}
\usepackage{microtype}
\usepackage{booktabs}
\hypersetup{pdfauthor={Tae Coshida},pdfdisplaydoctitle=true,pdftitle={A uniform Poincare inequality for site updates constrained by connection to a pinned source}}
\newcommand{\shortname}{A Poincar\'e inequality with a pinned source}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\D}{\mathcal D}
\newcommand{\PP}{\mathbb P}\newcommand{\pc}{p_{\mathrm c}}
\title{A uniform Poincar\'e inequality for site updates\\ constrained by connection to a pinned source}
\begin{document}
\maketitle
\begin{abstract}
On a lattice cube, pin the origin open and put independent Bernoulli
variables of density $p$ on all other sites. A site may refresh only if,
with that site removed, an open path joins the origin to one of its
neighbors inside the cube. We prove a spectral gap bounded away from
zero uniformly in the side length for every $d\ge2$ and every strictly
supercritical site density. In infinite volume the gap is positive
with the same lower bound for every nonempty finite set of pins at
that density. The gap vanishes
whenever the ordinary percolation probability is zero. The proof
localizes failed connection tests near two endpoints. Orthogonality
controls the resulting errors even though an arbitrarily large number
of tests use the same variables near the source. A product coupling
shows that the one-pin cube gap is nondecreasing in the density.
We give two routes to the supercritical estimate, one using local
uniqueness and one using a finite connection test at a lower density.
\end{abstract}

\section{The constraint and the gap}
An open neighbor can allow a local update in the one-spin facilitated
model. Suppose instead that the neighbor must be accessible from a
specified source along a currently open path. Even under a product
equilibrium law, a local change near the source can now affect permission
to update sites arbitrarily far away. We ask whether this dependence
forces the relaxation time to grow with the size of a box.

Use nearest-neighbor edges on $\Z^d$, $d\ge2$, and write
$B(u,r)=\{v:\|v-u\|_\infty\le r\}$ and $B_r=B(0,r)$.
Let $\Lambda$ be a cube $B_r$ or all of $\Z^d$. Let
$\varnothing\ne S\subset\Lambda$ be finite. Under $\pi_S$, sites in $S$
are open and the remaining variables are independent Bernoulli$(p)$,
where $0<p<1$. Write $\eta^{x,i}$ for the configuration obtained by
setting $\eta_x=i$. For a free site $x$ let $c_x$ indicate that in
$\eta^{x,0}$ an open path in $\Lambda$ joins a site of $S$ to a neighbor
of $x$. Paths of length zero are allowed. Thus $c_x$ is independent of
$\eta_x$. Write
\[
 \Var_x f=p(1-p)\big(f(\eta^{x,1})-f(\eta^{x,0})\big)^2,\qquad
 \D_{S,\Lambda}(f)=\sum_{x\in\Lambda\setminus S}\pi_S[c_x\Var_x f].
\]
The gap $g(S,\Lambda)$ is the infimum of
$\D_{S,\Lambda}(f)/\Var_{\pi_S} f$ over real cylinder functions of positive
variance. In finite volume this is the spectral gap for a heat-bath
clock of rate one at each free site, with rings suppressed when
$c_x=0$. In infinite volume we only use the variational definition.

Let $\theta(p)$ be the probability that the origin belongs to an infinite
open cluster for ordinary independent site percolation without pins,
and put $\pc=\inf\{p:\theta(p)>0\}$.

\begin{theorem}\label{thm}
For $d\ge2$ and $\pc<p<1$ there exists $a(d,p)>0$ such that
\[
   \D_{\{0\},B_r}(f)\ \ge\ a(d,p)\Var_{\pi_{\{0\}}}f
   \qquad (r\ge1)
\]
for every function on the pinned cube. The same $a(d,p)$ works at every density $u\in[p,1)$, both on these
cubes and for $g(S,\Z^d)$ with any nonempty finite $S$.
Conversely, at any density $0<p<1$ with $\theta(p)=0$,
$g(S,\Z^d)=0$ for every such $S$.
\end{theorem}

The paths in the first assertion stay in the same box as the function,
including when its support meets the boundary. We make no claim about
gap asymptotics as $p\downarrow\pc$. The proof does not require a
critical nonpercolation theorem. The case $p=\pc$ with $\theta(p)>0$
is left undecided. The common constant strengthens the formulation
in the first version \cite{first}.

\paragraph{Plan of proof.}
Section~\ref{lift} separates the comparison of densities and pin sets
from the construction of a bound at one density. Sections 3--5 give
a proof using the local uniqueness estimate of \cite{DRS}. Sections
6--7 give the alternative used in the formalization. A finite test
there allows different paths to start in different clusters. To
join their starting points we choose an intermediate density, then
transfer the inequality to the requested density. Both routes use
the ordered comparison.

\paragraph{Related work.}
For the FA-1f model, positivity of the gap is proved in
\cite[Theorem 6.3]{CMRT}. A facilitating neighbor in that model need
not connect to any specified set, so its lower bound does not pass by
pointwise comparison to our more restrictive rule.
Martinelli and Toninelli \cite[Theorems 2 and 2.6]{MT} develop a
constrained Poincar\'e inequality and give a nonlocal example in two
dimensions at high facilitating density. Their example requires two
neighbors in infinite facilitating clusters after the tested site is
made nonfacilitating. Our constraint can hold with only one open
neighbor, and can fail at a distant site when a finite source is isolated
even if the site has neighbors in an infinite cluster.
The use of ordered martingale differences and rare failures has a
precedent in \cite{MT}. The issue here is that a bound summing the
costs of all tests inspecting a particular source variable can depend
on the volume. We group the errors before estimating their norm.

\section{Two comparisons without loss in the constant}\label{lift}
Write $g_r(p)$ for the one-pin cube gap, with density now explicit.
\begin{proposition}\label{overlay}
For $0<p\le u<1$, $g_r(u)\ge g_r(p)$. Moreover at each density $u$,
\[
 \inf_{\varnothing\ne S\subset\Z^d,\ |S|<\infty}g(S,\Z^d)
 \ \ge\ \inf_{r\ge1}g_r(u).
\]
\end{proposition}
\begin{proof}
Take independent fields $X,Y$ on the free sites of the cube with
respective parameters $p$ and $b=(u-p)/(1-p)$. Then $Z=X\vee Y$
has parameter $u$. Freeze $Y$ and apply the inequality at $p$ to
$F(X)=f(X\vee Y)$. In the resulting energy the $x$-difference
vanishes if $Y_x=1$. Otherwise the difference is the one for $f$
at $Z$ and the permission at $X$ is bounded by that at $Z$,
because the tested site is closed in both tests. Neither the latter
permission nor the difference involves $Y_x$. Writing $\D_v$ for
the one-pin cube energy at density $v$ gives
\[
 \E_Y\D_p(F)\le
 \frac{(1-b)p(1-p)}{u(1-u)}\D_u(f)=\frac pu\D_u(f).
\]

For the variance expand $f(Z)$ in products of the standardized
coordinates $(Z_i-u)/\sqrt{u(1-u)}$. Conditional expectation given
$Y$ sends each one-site factor to a centered variable with squared
norm $1-p/u$, by total variance. The products on different subsets
remain orthogonal by independence. Thus each nonconstant squared
coefficient contributes at most a fraction $1-p/u$ to the variance
of the conditional mean. Consequently
\[
 \E_Y\Var_X F\ge (p/u)\Var_u f .
\]
The two factors cancel. This also works for $p=u$.

For the second assertion choose any $z\in S$. Translate the one-pin
cube to $z$ and take its radius large enough to contain $S$ and the
support of the cylinder function. Use the function of the free sites
outside $S$ only, ignoring $S\setminus\{z\}$. Its variance is unchanged
and the ignored sites contribute zero energy. Under the coupling
that opens these extra sites, every path allowed from $z$ in the cube
remains allowed from $S$ in the lattice, even with the tested site
closed. The coordinate variances outside $S$ are unchanged. The
energy can therefore only increase. No connectivity of $S$ is needed.
\end{proof}

\section{An ordered comparison}
Let $I$ be a finite subset of $\Z^d$, with any total order $\prec$,
carrying independent coordinates. We allow an independent auxiliary
random variable, possibly a vector. The function $f$ depends only on
the coordinates in $I$. Write $P_x$ for integration in coordinate $x$,
$P_{<x}=\prod_{y\prec x}P_y$, and $\Var_x f=P_x[(f-P_xf)^2]$.
All expectations and norms in this section include the auxiliary law.

\begin{lemma}\label{order}
Let $K$ and the indices $k$ be positive integers. For each $x\in I$ let $a_x$ be an indicator measurable with respect to
the earlier coordinates and the auxiliary variable. Suppose
$1-a_x=\sum_{k\ge K} b_{x,k}$, with only finitely many nonzero indicators.
Each $b_{x,k}$ may depend on the auxiliary variable and on earlier
coordinates in $B(0,3k)\cup B(x,3k)$ only. If
$\E b_{x,k}\le e_k$ and
\[
 D_k=(6k+1)^d+(3k+1)^d,\qquad
 \delta=\sum_{k\ge K}\sqrt{D_k e_k}<1,
\]
then $(1-\delta)^2\Var f\le\sum_x \E[a_x\Var_x f]$.
\end{lemma}
\begin{proof}
The conclusion is immediate for constant $f$. Otherwise
center $f$ and telescope the successive integrations, obtaining
\[
 h_x=P_{<x}(1-P_x)f,\qquad f=\sum_x h_x,\qquad
 \sum_x\|h_x\|_2^2=\|f\|_2^2 .
\]
Indeed $P_xh_x=0$, and $h_y$ does not involve $x$ for $x\prec y$.
Also $\|b_{x,k} h_x\|_2^2\le e_k\|h_x\|_2^2$ by independence.

At fixed $k$, give each site of $I\cap B(0,3k)$ a separate color.
Use a disjoint palette for the remaining sites, coloring by the vector
of residues modulo $3k+1$. If $x\prec y$ have the same color, both
belong to the second palette. In particular $\|x\|_\infty>3k$, and
some coordinate differs by at least $3k+1$. Thus $b_{y,k}$ omits $x$.
The factor $b_{x,k}$ also omits $x$, and $h_y$ has already been
averaged over $x$. With the auxiliary randomness held fixed,
\[
 P_x(b_{x,k}h_x b_{y,k}h_y)
   = b_{x,k} b_{y,k} h_y P_x h_x=0 .
\]
It matters that we average over $x$, since $h_x$ may depend on $y$.
Put $v_i=\sum_{x\text{ of color }i}b_{x,k}h_x$.
Cauchy--Schwarz gives
$\|\sum_i v_i\|_2^2\le D_k\sum_i\|v_i\|_2^2$ without any
orthogonality between colors. Within each color the cross terms
vanish by the preceding identity. Therefore
\[
 \Big\|\sum_x b_{x,k}h_x\Big\|_2^2
 \le D_k\sum_x\|b_{x,k}h_x\|_2^2\le D_ke_k\|f\|_2^2 .
\]
By the triangle inequality $\|\sum_x(1-a_x)h_x\|_2\le\delta\|f\|_2$.
Since $P_x(a_xh_x)=0$, it follows that
\begin{align*}
 (1-\delta)\|f\|_2^2
 &\le\sum_x\E[f a_x h_x]=\sum_x\E[((1-P_x)f)a_xh_x]\\
 &\le\Big(\sum_x\E[a_x\Var_x f]\Big)^{1/2}\|f\|_2 .
\end{align*}
This proves the claim.
\end{proof}

\section{Connection tests inside the earlier sites}
Assume $p>\pc$. We first use ordinary percolation. Let $H_s$ be the
set of open sites whose full cluster has $\ell^1$-diameter at least
$s$. The local uniqueness condition S1 of Drewitz, R\'ath and
Sapozhnikov \cite[(1.5)--(1.7), Section 2.1]{DRS}, applied to Bernoulli
site percolation, gives a nonincreasing bound $\psi(s)$ decaying
faster than every inverse power such that
\begin{align}
 \mathbb P(H_s\cap B(u,s)=\varnothing)&\le\psi(s),\label{big}\\
 \mathbb P\big(\exists v,w\in H_{s/10}\cap B(u,s):
             v\not\leftrightarrow w\text{ in } B(u,2s)\big)
 &\le\psi(s).\label{local}
\end{align}
Indeed, Section 2.1 covers independent site percolation in every
$d\ge2$ for $p_c<p<1$. In S1 the radius of the boxes is in the
sup norm, whereas the cluster diameter is in the $\ell^1$ norm.
At fixed $p$, for some $\Delta>0$ and all sufficiently large $s$ the
two failure probabilities are at most
$\exp[-(\log s)^{1+\Delta}]$. Take this expression for $\psi(s)$
there and one at smaller scales. Translation invariance gives the same
estimates at every center. For estimates involving full clusters,
extend the ordinary field outside the finite cube by independent
Bernoulli$(p)$ variables. These are the only percolation estimates we use.

For $s\ge2$ take the lexicographically first $X(u,s)$ in $B(u,s)$
whose open component \emph{inside} $B(u,2s)$ has $\ell^1$-diameter at
least $s$, if one exists. A point of $H_s\cap B(u,s)$ qualifies.
Indeed, if its full cluster exits $B(u,2s)$, the part of an exit path up
to the inner boundary already has the required diameter. Thus the
probability of a missing selection is at most $\psi(s)$.

For centers $u,u'$ at sup distance at most one and scales $s,s'$ differing
by at most one, put $b=\max(s,s')$. Test that both selections exist and
are connected inside $B(u,8b)$. This test uses only sites of that box.
Both selected sites belong to $B(u,4b)$ and have full cluster diameter
at least $b-1\ge4b/10$. By \eqref{local} the failure probability is at
most
\begin{equation}\label{link}
 \psi(s)+\psi(s')+\psi(4b).
\end{equation}
Full clusters enter the estimate only. Every actual test is finite.

\paragraph{A radial sequence.}
Fix $K\ge128$ and $r>2K$. Pin $A=B_{2K}$ open, and order
$I=B_r\setminus A$ by increasing sup norm, breaking ties arbitrarily.
For the tests replace the pins by auxiliary independent Bernoulli$(p)$
variables, shared across tests. A function of the free sites ignores
these variables.

For $x\in I$ let $n=\|x\|_\infty$. For integers $K\le t\le n-K$ round
each coordinate of $tx/n$ towards zero to get $u_t$, and put
\[
 k_t=\min(t,n-t),\qquad s_t=\lfloor k_t/32\rfloor .
\]
A coordinate with $|x_i|=n$ becomes exactly $\pm t$.
All other rounded coordinates have absolute value at most $t$ and
change by at most one at the next step. Thus $\|u_t\|_\infty=t$ and
consecutive centers have sup distance one. Consecutive depths $k_t$
differ by at most one, so the same holds for the scales. Apply the preceding
test to each successive pair, using the same selection wherever a node
is shared. The link starting at $t$ has depth $k=\min(t,n-1-t)$.
There is a link even for $n=2K+1$, when $t=K$ is the only
starting index. The test box is centered at the first point $u_t$.
Both $k_t$ and $k_{t+1}$ lie in $[k,k+1]$, so its radius $R$ satisfies
\[
 R=8\max(s_t,s_{t+1})\le(k+1)/4<k,\qquad t+R\le t+k\le n-1.
\]
Thus the test stays in $B_{n-1}$ even at $n=r$ and never examines $x$.
For $k=t$ the box lies in $B(0,3k)$. Otherwise $n-t=k+1$, and
rounding changes each coordinate by less than one. Hence
\[
 \|x-u_t\|_\infty+R\le k+2+(k+1)/4\le3k.
\]
This gives containment in $B(x,3k)$.

Let $a_x$ mean all tests succeed and $b_{x,k}$ mean the smallest depth
of a failed test is $k$. Determining the latter requires only tests of
depth at most $k$. There are at most two links at each depth, so
\eqref{link} gives $e_k=6\psi(\lfloor k/32\rfloor)$ in Lemma~\ref{order}.
Neither independence of the tests nor any ordering of failures along
the path is needed. Choose $K=K(d,p)$ large enough that $\delta\le1/2$.
We obtain
\begin{equation}\label{aux}
 \Var_{\pi_A} f\le4\sum_{x\in I}\E[a_x\Var_x f].
\end{equation}
On success the selected sites form a chain of open connections from a
site in $A$ to a site in $W_x=B(x,2K)\cap B_r$, since the endpoint
centers are at most $K+1$ from their respective ends and the selection
radii are at most $K/32$ there. Restoring the pins can only open more sites. The connecting paths
still avoid $x$ and lie inside the cube.

\section{From a connection to legal updates}
We record the cost of opening a finite region. With exterior variables
fixed, suppose the $m$ free sites of a region can be ordered so that
each is allowed once its predecessors are open, regardless of the
remaining coordinates. Write $\eta^j$ for the configuration with the
first $j$ forced open. At the $j$th step, conditioning on the first
$j-1$ being open costs $p^{-(j-1)}$. Averaging the squared change at
the next site contributes $\Var_{x_j} f/p$ because the change is zero
if it was open. Since permission holds under the conditioning,
\[
 \E_{\rm in}|f(\eta^j)-f(\eta^{j-1})|^2
 \le p^{-j}\E_{\rm in}[c_{x_j}\Var_{x_j} f].
\]
Here $\E_{\rm in}$ integrates the free sites inside. Consequently
\begin{equation}\label{force}
 \Var_{\rm in} f\le\E_{\rm in}|f(\eta)-f(\eta^m)|^2
 \le m p^{-m}\sum_{j=1}^m\E_{\rm in}[c_{x_j}\Var_{x_j} f].
\end{equation}

Let $G_x$ mean that $W_x$ meets $A$ or that an open path outside
$W_x$ joins $A$ to the exterior vertex boundary of $W_x$, with the path and boundary
taken in $B_r$. This event uses only the exterior. Taking the first
entrance of the successful path shows $a_x\le{\bf1}_{G_x}$.
On $G_x$, start at the pins inside $W_x$ or at an entrance chosen from
the exterior, and open in breadth-first order. This is possible since
the clipped box is a connected rectangle. Conditional on the exterior,
the average of $\Var_x f$ is at most the variance over all free sites
of $W_x$. With $V=(4K+1)^d$, each $W_x$ contains at most $V$ sites,
and each site occurs in at most $V$ such boxes. Integrating
\eqref{force} on $G_x$ in \eqref{aux} therefore gives
\begin{equation}\label{large}
 \Var_{\pi_A}f\le 4V^2p^{-V}\D_{A,B_r}(f).
\end{equation}
The exterior parts of the paths need no updates.

\paragraph{Removing extra pins.}
For any finite connected $A\supset S$ in the domain put $m=|A\setminus S|$
and $h=f|_{A=1}$, viewed as a function of the exterior. Starting from
$S$, force the other sites of $A$ open in connected order. The estimate
for the squared change in \eqref{force} gives
$\pi_S[(f-h)^2]\le mp^{-m}\D_{S,\Lambda}(f)$. Write $E$ for the event that all sites in $A$ are open.
The product law gives $\pi_S(E)=p^m$ and
$\pi_S(\,\cdot\mid E)=\pi_A$. Write $c_x^S,c_x^A$ for the two permissions.
For $x\notin A$, on $E$ these are equal. Indeed a path starting in $S$
also starts in $A$. In reverse, prepend a path in $A$ from $S$ to the
chosen starting point and erase loops. This avoids $x$ because $x\notin A$.

The two evaluations $\eta^{x,0},\eta^{x,1}$ both belong to $E$ when
$\eta\in E$ and $x\notin A$. Restriction to $E$ thus commutes with the
difference in $\Var_x$, so $\Var_x h=\Var_x f$ on $E$. Consequently
\[
 p^m\D_{A,\Lambda}(h)
 =\sum_{x\notin A}\pi_S[\mathbf1_E c_x^S\Var_x f]
 \le\D_{S,\Lambda}(f),
\]
where the sum is over sites of $\Lambda$ outside $A$. Only finitely many
terms are nonzero for cylinder functions.
If the inverse gap
with pins $A$ is bounded by $C_A$, then
\begin{equation}\label{unpin}
 \Var_{\pi_S} f
 \le 2\pi_S[(f-h)^2]+2\Var_{\pi_A}h
 \le 2p^{-m}(m+C_A)\D_{S,\Lambda}(f).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm}]
For $r>2K$ apply \eqref{unpin} to \eqref{large} with $S=\{0\}$.
For $r\le2K$ apply \eqref{force} to the whole cube from the origin,
with cost at most $Vp^{-V}$. For instance one may take
\[
 a(d,p)=\left[\max\{Vp^{-V},\,
     2p^{-(V-1)}(V-1+4V^2p^{-V})\}\right]^{-1}.
\]
Here $|B_{2K}|=V$ and $K$ is independent of $r$.

Proposition~\ref{overlay} transfers this constant to all higher
densities below one and all the stated pin sets.

Finally, if $\theta(p)=0$, there is almost surely no infinite cluster,
also after conditioning all of $S$ open, an event of positive probability.
The union of the clusters meeting $S$ is then finite almost surely.
Removing $x$ cannot enlarge this union, so $c_x\to0$ almost surely as
$\|x\|_\infty\to\infty$. For any sequence of free sites going to infinity the cylinder functions
$f_x=(\eta_x-p)/\sqrt{p(1-p)}$ have variance one. Their coordinate
variances equal one at $x$ and zero elsewhere. Thus their energies
$\pi_S[c_x]$ tend to zero by bounded convergence, proving the claim.
\end{proof}

\section{A finite test at a lower density}\label{test}
We now give the second argument. We state explicitly which estimates
we take from the formal development \cite{code}. The proof above is
independent of those estimates. All probabilities in the next two
sections use ordinary site variables without pins.

For integers $r\ge1$, $0\le s\le r$, $k\ge0$, let
$E=\{-1,0,1\}^d\setminus\{0\}$. Write $C_k(s,r)$ for the event that
for every $e\in E$ an open path connects $B_s$ to $B(8re,s)$
inside $B_{(16+8k)r}$. There is no common starting point requirement.
Put
\[
 M=(2s+1)^d,\quad
 A_d=2\cdot192^{2d+4}577^{2d},\qquad K_k=2A_d(7+2k)^d.
\]
\begin{proposition}\label{finite}
Let $d\ge2$ and $0<p<u<1$. If one choice of $k,s,r$ satisfies
\begin{equation}\label{certificate}
 \PP_p(C_k(s,r)^c)\le K_k^{-1},\qquad
 r(u-p)p^M\ge K_k\,3^d M ,
\end{equation}
then $\inf_{R\ge1}g_R(u)>0$. The same lower bound holds for all
finite nonempty pin sets in infinite volume.
\end{proposition}

\subsection{Joining paths near a seed}
Let $F(s,r)$ mean that two open sites in $B_s$ have open paths
to the exterior of $B_{4r}$ but are disconnected inside $B_{4r}$.
The event can be tested up to the first exterior step.
\begin{lemma}\label{fork}
There exists $p<q<u$ with
\[
 \PP_q(F(s,r))\le\frac{3^d M}{r(u-p)p^M}.
\]
\end{lemma}
\begin{proof}
Choose $2r\le t\le3r$ so that the inner vertex boundary of $B_t$
has size at most $|B_{3r}|/r$, by summing over the disjoint shells.
Let $J$ count the equivalence classes on this boundary under open
connectivity inside $B_t$, with each closed site a singleton. Opening
sites cannot increase $J$. Let $I_v(q)$ be the expected decrease in
$J$ when site $v$ is set to one instead of zero at density $q$.
Differentiating the finite product expectation one coordinate at a
time and applying the mean value theorem gives some $q\in(p,u)$ with
\[
 \sum_{v\in B_t} I_v(q)\le |B_{3r}|/[r(u-p)].
\]
For $z\in B_r$, the seed $B(z,s)$ is in $B_t$ and
$B_t\subset B(z,4r)$. On the translate of $F(s,r)$ the two paths
hit the boundary of $B_t$ in different classes. Opening the seed
merges them because the seed is connected. Its expected drop in $J$
is bounded by $p^{-M}\sum_{v\in B(z,s)}I_v(q)$: open the sites in
order and bound each nonnegative difference conditioned on earlier
sites being open by its unconditional mean divided by the probability
of the conditioning. Sum over $z$. Each site occurs at most $M$ times
and $|B_{3r}|/|B_r|\le3^d$. This proves the estimate.
\end{proof}

\subsection{From a mesh to the gap}
We use two results from \cite{code}, namely
\texttt{Renormalization.contract} and \texttt{finite\_scale\_gap}.
Their combined implication is as follows. A block of radius $t\ge1$
chooses at each $x$ a site in $B(x,t)$ and a good event, both
determined there. At good centers at sup distance at most one the
chosen sites must be joined by an open path in the first center's
$t$-box, including the coincident-center case. If uniformly in $x$
the probability of some bad center in $B(x,t)$ is at most $1/A_d$,
the one-pin cube gaps have a common positive lower bound.

The iteration in \texttt{MassStep.lean} and \texttt{ScaleFree.lean}
replaces $t$ by $192t$ and a neighborhood failure bound $v$ by
$577^{2d}v^2$. The deterministic step routes around one bad region
in dimension at least two. Failure requires two separated bad
neighborhoods whose determining boxes are disjoint. The square
comes from independence after the locations are fixed. Controlling
a whole neighborhood allows the union bound to run over a bounded
grid at each scale. In particular $t^{2d+4}v$ decreases by at least
a factor of two whenever $A_d v\le1$. This pays the polynomial
cost of the finite-scale ordered comparison. We invoke the formal
block implication here, including its geometric routing step.

\begin{proof}[Proof of Proposition~\ref{finite}]
Use Lemma~\ref{fork} at the indicated scale. At $q$ each of
$C_k(s,r)^c$ and $F(s,r)$ has probability at most $1/K_k$,
the first by monotonicity. At each mesh point $y\in(8r)\Z^d$
require the translated connection event and absence of the translated
fork. Select the first site in $B(y,s)$ with a path out of $B(y,4r)$,
using a fixed order and a default site if none exists.
When the requirements hold a selection exists, and every such
starting site joins it inside $B(y,4r)$. In fact each connection
to another seed travels at least $8r-s>4r$ from the center.
The same holds on reversal at the far endpoint. Thus good adjacent
mesh points have connected selections, including diagonal neighbors.

Round each lattice center down coordinatewise to the mesh and use
its mesh point's selection and good event. Neighboring centers
round to equal or adjacent mesh points. With $t=(24+8k)r$ the
entire connection, including the two joins at the ends, lies in
the first center's $t$-box. The choices and tests are local to
that box as well. A $t$-box rounds to at most $(7+2k)^d$ mesh
points since $t/(8r)=3+k$ is integral. The neighborhood failure
probability is therefore at most $2(7+2k)^d/K_k=1/A_d$.
Apply the block implication and Proposition~\ref{overlay}.
\end{proof}

\section{Why a sufficiently wide test succeeds}
The main difficulty in \eqref{certificate} is the factor $p^M$.
Increasing the seed radius with the observation scale could destroy
the second inequality. We first choose a width, then a fixed seed,
and only then take the scale large.

\subsection{The site exploration estimate}
For an open set $A$ and seed $S$, let $R(A,S)$ be the least set
containing $S$ and all neighbors of each of its open members.
This exploration records the first closed boundary. The following
surface estimate is the probabilistic input from
\texttt{Shore.tail} in \texttt{shore/SurfaceTail.lean} \cite{code}.
For $\pc<u<1$ there exist $0<p<u$, $c>0$ and an integer $L\ge1$
such that for finite seeds $S$ and finite boxes $V$, for $n\ge1$,
\begin{equation}\label{surface}
 \PP_p\{R(A,S)\subseteq V,\ |R(A,S)|\ge(Ln)^d\}
 \le \exp(-c n^{d-1}).
\end{equation}
The finite formulation samples a sufficiently padded region around
$V$. For $S\subset V$ the event is decided by exploration until
the first exit or exhaustion. Its probability is therefore unchanged
in the full product law. For $S\not\subseteq V$ it is empty.

The strategy for obtaining surface decay and using volume growth
comes from Diskin, Easo, Ramanan Radhakrishnan, Sudakov and Tassion
\cite{DERRST}. The site version needs care: two explorations that
see the same closed site need not be connected. The formal proof
starts strictly between $\pc$ and $u$ and reserves independent
additional site layers below $u$. For a deterministic set of at
least $(Ln)^d$ sites the exterior exploration yields a lower
exponential moment for contacts (\texttt{Shore.at\_sea}). On the
event of trapping, sites reached from both sides must stay closed.
The corresponding weighted expectation is at most one. Resampling
outside the explored set, whose value is determined by the sites
it contains, permits the deterministic-set estimate to be used
for the random exploration (\texttt{Shore.balance}). These are
the dependencies of \eqref{surface}, for which we refer to the
formal proof.

\begin{lemma}\label{bulk}
For this $p$ there is an integer $h\ge1$ such that for every
$\varepsilon>0$ there exists $s$ with the following property for all
$n\ge2s+1$. With probability at least $1-\varepsilon$, at least
$n^d$ open sites are joined to $B_s$ inside $B_{hn}$.
\end{lemma}
\begin{proof}
Set $a=1/(1-p)$ and choose an integer $H\ge L$ so large that
$Hc/2\ge aL^d(2^d-1)$. Take $S=B_{Lm}$ for an integer $m\ge1$
to be chosen. Put $R_j=R(A\cap B_j,S)$ for $j\ge Hm$.
The fringe $R_j\setminus B_j$ lies in $B_{j+1}$. If
$|R_j|\ge(Lb)^d$ and the fringe has at most $cb^{d-1}/(2a)$
sites, closing the fringe traps the exploration inside $B_{j+1}$
without reducing its recorded size. Conditional on the interior,
this costs probability at least $\exp(-cb^{d-1}/2)$ since
$1-p\ge e^{-a}$. By \eqref{surface} the probability of this
large exploration with small fringe is at most $\exp(-cb^{d-1}/2)$.

Suppose $|R_{Hb}|\ge(Lb)^d$ but $|R_{H(b+1)}|<(L(b+1))^d$.
The $H$ fringes at radii $Hb+1,\ldots,H(b+1)$ are disjoint
and lie outside $R_{Hb}$, all within $R_{H(b+1)}$.
Since $(b+1)^d-b^d\le(2^d-1)b^{d-1}$, one fringe is small
in the preceding sense. Starting at $b=m$, where the seed supplies
the bound, the total failure probability is at most
$H\sum_{b\ge m}\exp(-cb^{d-1}/2)$. Choose $m$ making this less
than $\varepsilon$, possible since $d\ge2$.

Take $s=Lm$, $b=(2d+1)n$ and $h=H(2d+1)$. Every recorded site
outside $S$ is a neighbor of a reached open site in $B_{Hb}$.
If there are $J$ such open sites then
$(Lb)^d\le (2s+1)^d+2dJ$ on success. This gives $J\ge n^d$.
\end{proof}

\subsection{A common displacement in every direction}
\begin{proof}[Second proof of the supercritical assertion]
Let $D=|E|$, $N=(2(8+h)+1)^{dD}+1$ and $k=(16+h)N$.
Choose $0<\alpha<1/(3^d K_k)$ and use Lemma~\ref{bulk} with
$\varepsilon<\alpha^{N^2}/(ND)$. For $n\ge2s+1$ and
$0\le i<N$, $e\in E$, form the set $U_{i,e}$ of open sites joined
to $B(8ine,s)$ inside $B(8ine,hNn)$. By translation and a union
bound, except with probability less than $\alpha^{N^2}$ all these
sets have size at least $(Nn)^d$.

For each $i$ take the Cartesian product over $e$ of $U_{i,e}$.
On success each product has size at least $(Nn)^{dD}$. They lie
in $B_{(8+h)Nn}^{\,D}$, of cardinality strictly less than
$N(Nn)^{dD}$. Two products therefore intersect. This enforces the
\emph{same} pair $i<j$ in every direction.

For each pair the event of disjoint products is decreasing.
Positive association for the independent sites bounds the probability
that all pairs are disjoint from below by the product of their
probabilities. Hence some deterministic pair has disjointness
probability less than $\alpha$. For this pair put $r=(j-i)n$.
An intersection gives a common \emph{open} site in each direction,
so the two paths concatenate. Translate each direction separately
by $-8ine$. Its path fits in $B_{(16+8k)r}$ since
$(16+h)Nn\le(16+8k)r$. These translations need not preserve a
joint event. Translation invariance for each direction followed
by a union bound gives
\[
 \PP_p(C_k(s,r)^c)\le D\alpha<1/K_k .
\]
Here $r\ge n$ while $k,s,p$ are fixed. Taking $n$ sufficiently
large ensures the second inequality in \eqref{certificate}.
Proposition~\ref{finite} finishes the proof.
\end{proof}

\section*{Formal verification and scope}
The final statements \texttt{Shore.pinned\_gap} and
\texttt{Shore.uniform\_bound} in \texttt{shore/PinnedGap.lean}
give the two implications and the expanded positive bound.
The higher-density comparison is \texttt{Density.box\_lift}.
The site estimate, two-arm argument and mesh implication are in
\texttt{shore/SurfaceTail.lean}, \texttt{seeds/IntervalArms.lean}
and \texttt{shore/Wide.lean}. The final composition is in
\texttt{shore/ConnectionScale.lean}. The formal proof uses the
second route. The first route cites \cite{DRS} and gives a
separate paper proof. Neither route yields a mixing-time asymptotic.

For the pinned snapshot in \cite{code}, run
\texttt{bash verification/shore.sh} with Lean 4.37.1.
The project records checks of 214 declarations across the build
of 115 modules and replay with Lean's export checker and nanoda.
These checks apply to the formal statements and their dependencies.
The explanatory proofs here are not a line-by-line transcription.

The research was human-directed. AI systems developed arguments,
formalizations and text and assisted with literature searches and
checks. Earlier AI reviews shared the input from \cite{DRS}.
This revision adds the density comparison and the finite-test route
to \cite{first}. No human peer review is claimed.

\end{document}